\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.82in,top=0.67in,bottom=0.67in]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18282D}
\definecolor{accent}{HTML}{155B63}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{unicode=true,pdftitle={Lowering the Moore bound for diameter three by order √d},pdfauthor={Adam Henriksson}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\AtBeginDocument{\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{12pt plus 3pt minus 2pt}{6pt plus 2pt}{\normalfont\Large\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{8pt plus 2pt minus 1pt}{-0.6em}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\color{ink}
{\small\sffamily\color{accent} 15 November 2026\par}
\vspace{0.45em}
{\centering\huge\bfseries\boldmath Lowering the Moore bound for\\diameter three by order \(\sqrt{d}\)\par}
\vspace{0.42em}
{\centering\large Adam Henriksson\par}

\textbf{Abstract.}
Let \(n(d,3)\) be the largest order of a finite simple connected undirected graph of maximum degree at most \(d\) and diameter at most three, and let \(M(d,3)=1+d(1+(d-1)+(d-1)^2)\) be the Moore bound. We give a computer-assisted proof that
\[
 \liminf_{d\to\infty}
 \frac{M(d,3)-n(d,3)}{\sqrt{d-1}}
 \ \ge\ \frac{1}{2\sqrt{2}}.
\]
This answers the 1981 question of Bermond and Bollob\'as even with the diameter fixed at three. We also show that the defect exceeds \(\sqrt{d-1}/8\) for every \(d\ge1025\). The proof has been verified in Lean~4. The results have not been independently reviewed.

\section{The degree--diameter question}

For integers \(d\ge3\) and \(k\ge2\), let \(n(d,k)\) be the maximum order of a finite simple connected undirected graph with maximum degree at most \(d\) and diameter at most \(k\). Counting vertices at each distance from a fixed vertex gives the Moore bound \(M(d,k)=1+d\sum_{j=0}^{k-1}(d-1)^j\). Hoffman and Singleton credit E.~F. Moore with the first results on equality in this bound \cite[\S1]{hs}. Bermond and Bollob\'as asked whether the difference \(M(d,k)-n(d,k)\) is unbounded as \(d\) and \(k\) vary \cite[\S1]{bb}. We call this difference the Moore defect.

Hoffman and Singleton ruled out equality at diameter three for \(d\ge3\) \cite[\S6]{hs}. Erd\H{o}s, Fajtlowicz, and Hoffman excluded defect one at diameter two for \(d\ge3\) \cite{efh}. Bannai and Ito extended this to all diameters \(k\ge2\), as did Kurosawa and Tsuji \cite{bi,ms}. In particular, \(n(d,3)\le M(d,3)-2\) for \(d\ge3\). Miller and \v{S}ir\'a\v{n} also survey the results for defect two \cite[\S3.2]{ms}. For vertex-transitive graphs of any fixed degree \(d\ge3\), Exoo, Jajcay, Ma\v{c}aj, and \v{S}ir\'a\v{n} showed that the defect exceeds any fixed constant for a set of diameters of asymptotic density one \cite{exoo}.

Filipovski and Jajcay claimed a positive answer in the 2018 version of their paper \cite[Theorem~3.1]{fj18}. In their notation, \(G_{k,d}\) is the Moore polynomial for fixed degree \(k\) and varying diameter \(d\). Their argument uses continuity near \(\pm2\sqrt{k-1}\) to estimate this polynomial at a nontrivial adjacency eigenvalue of largest modulus. In our reading, the proof gives no estimate ensuring that this eigenvalue falls inside the required neighborhood. Continuity gives a tolerance \(\delta_d\) for each diameter. The qualitative Alon--Boppana bound guarantees that the modulus eventually exceeds \(2\sqrt{k-1}-\delta\) for each \emph{fixed} \(\delta>0\) \cite[Prop.~4.2]{lps}. The published version shows that if the defect were bounded, then for each fixed degree \(k\) and all sufficiently large even diameters, the extremal graphs would be Ramanujan \cite{fj21}. This means their nontrivial eigenvalues have modulus at most \(2\sqrt{k-1}\) \cite[Def.~1.1]{lps}. Eze and Jajcay still list the question as open \cite[\S1]{ej}.

Delorme's polarity constructions approach the Moore bound along sequences of degrees at diameters two, three, and five \cite{delorme,bss}. At diameter three, Bachrat\'y, \v{S}iagiov\'a, and \v{S}ir\'a\v{n} constructed Cayley graphs on \(d^3-O(d^{5/2})\) vertices for infinitely many degrees \(d\) \cite{bss}. Cames van Batenburg and Korsky obtain \(n(d,k)\sim d^k\) as \(d\to\infty\) for each fixed \(k\). Their preprint records the additive question of Bermond and Bollob\'as as open \cite[Remark~3.2]{ck}.

\begin{samepage}
\begin{theorem}\label{thm:main}
For \(n(d,3)\) and \(M(d,3)\) as above,
\[
 \liminf_{d\to\infty}
 \frac{M(d,3)-n(d,3)}{\sqrt{d-1}}
 \ge \frac{1}{2\sqrt2}.
\]
Consequently \(\sup_{d\ge3,\,k\ge2}(M(d,k)-n(d,k))=+\infty\).
\end{theorem}
\end{samepage}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

The key step is to use the odd integer \(\det(I+2A)\), where \(A\) is the adjacency matrix. For an almost extremal graph, the degree-three Moore polynomial confines the nontrivial eigenvalues to neighborhoods of \(-1/2\) and \(\pm\sqrt{2(d-1)}\). The sum of the squares of the eigenvalues forces roughly half or more into the neighborhood of \(-1/2\). Their factors \(|1+2\lambda|\) in the determinant are small, and the other factors cannot offset them if the defect is too small. We show that the resulting product is less than one, contradicting oddness.

Fix \(0<c<1/(2\sqrt{2})\). Suppose that for arbitrarily large \(d\) there is a graph \(G\) with maximum degree at most \(d\), diameter at most three, and defect \(s=M(d,3)-|V(G)|\le c\sqrt{d-1}\). Write \(r=d-1\), \(t=\sqrt r\), and \(n_G=|V(G)|\). A vertex of degree at most \(d-1\) can reach at most \(1+(d-1)(1+r+r^2)\) vertices in three steps. This is the diameter-three case of the usual regularity bound \cite[eq.~(1)]{fj18}. It would give \(s\ge1+r+r^2\), so \(G\) is \(d\)-regular for large \(d\).

\paragraph{The defect matrix.}
Let \(I\) be the identity and \(J\) the all-ones matrix. We use the classical walk polynomials \cite[\S6]{hs} (see also \cite{singleton,bi}). For lengths \(0,1,2,3\), the matrices with \((u,v)\) entry equal to the number of nonbacktracking walks from \(u\) to \(v\) are \(I,A,A^2-dI,A^3-(2d-1)A\). The general walk-count formula is also given by Dinitz, Schapira, and Shahaf \cite[Claim~5]{dss18}.

In a walk of length three from \(u\) to \(v\), a reversal at either of the two possible positions requires \(u\) and \(v\) to be adjacent. For each position there are then \(d\) choices, with the walk \(u,v,u,v\) counted twice. Summing the four matrices gives the cubic Moore polynomial. Write \(B=P_r(A)-J\) for the defect matrix, as in Delorme and Pineda-Villavicencio \cite[eq.~(4)]{dp}.
\[
 P_r(A)=J+B,\qquad P_r(x)=x^3+x^2-2rx-r .
\]
Every pair of vertices is joined by a shortest path of length at most three, so \(B\) has nonnegative entries. Its row sum is \(M(d,3)-n_G=s\). If \(\lambda\) is an eigenvalue of \(A\) on the orthogonal complement of the all-ones vector, then \(P_r(\lambda)\) is an eigenvalue of \(B\) because \(J\) vanishes on that subspace. The row-sum bound gives \(|P_r(\lambda)|\le s\), the diameter-three case of the spectral inequality used by Dinitz, Schapira, and Shahaf \cite[Theorem~1]{dss18} (see also \cite{dss20}). The all-ones vector has eigenvalue \(d\), which has multiplicity one since \(P_r(d)=M(d,3)>s\).

\paragraph{Bounds on the eigenvalues.}
In what follows, \(\lambda\) ranges over the eigenvalues on that orthogonal complement. If \(z=|\lambda|\ge2t\), then for \(t\ge3\) and \(s\le r\),
\[
 |P_r(\lambda)|\ \ge\ z(z^2-2r)-(z^2-r)\
 \ge\ (z/2-1)z^2\ \ge\ 4r>s .
\]
Thus \(|\lambda|<2t\). To distinguish the central eigenvalues from those with square near \(2r\), call an eigenvalue inner if \(\lambda^2<3r/2\), and outer otherwise. The terms involving \(r\) in \(P_r\) cancel at \(-1/2\), where \(P_r(-1/2)=1/8\). To measure distance from this point, set \(y=2\lambda+1\). Then
\[
 8P_r(\lambda)=1-y(8r+1+y-y^2).
\]
For an inner eigenvalue, \(8r+1+y-y^2=8r+1-4\lambda^2-2\lambda\ge r\) when \(r\ge6\), since \(2|\lambda|\le2\sqrt{3r/2}\le r\). Hence \(|y|\le(1+8s)/r\). Once this bound is at most \(1/2\), we have \(1+y-y^2\ge1/4\), and therefore \(|2\lambda+1|\le(s+1/8)/r\).
For an outer eigenvalue, \(s\le r\) and \(\lambda^2\ge3r/2\).

\begin{samepage}
Using \(P_r(\lambda)=\lambda(\lambda^2-2r)+\lambda^2-r\) gives
\[
 |\lambda^2-2r|\le\frac{s+\lambda^2-r}{|\lambda|}\le|\lambda|<2t.
\]
Thus \(\lambda^2\ge2r-2t\) and \(|2\lambda+1|\le1+2\sqrt{2r+2t}\) for every outer eigenvalue.
\end{samepage}

\paragraph{The determinant.}
Each diagonal entry of \(A^2\) is \(d\), so the sum of the squares of the eigenvalues is \(\operatorname{tr}(A^2)=n_G d\). Let \(N=n_G-1\), and let \(q\) count the outer eigenvalues with multiplicity. Removing the contribution \(d^2\) of the all-ones vector, we obtain
\[
 \frac qN\le \frac{n_G d-d^2}{N(2r-2t)}
 \le\frac{d}{2r-2t}\le\frac12+\frac1t\qquad(t\ge3).
\]
Put \(D=|\det(I+2A)|\). The matrix \(I+2A\) reduces to \(I\) modulo~\(2\), so its determinant is odd. Thus \(D\ge1\) and every factor \(1+2\lambda\) is nonzero. Suppose that \(0<a\le b\) and that \(a\) and \(b\) bound \(|1+2\lambda|\) on the inner and outer eigenvalues, respectively. Taking logs of the product gives \(\log D\le\log(2d+1)+N\log a+q\log(b/a)\). Since \(\log(b/a)\ge0\), the bound on \(q/N\) gives
\begin{equation}\label{eq:log-det}
 0\le\log D\le\log(2d+1)
 +N\left(\frac12\log(ab)+\frac{\log(b/a)}{t}\right).
\end{equation}

Under \(s\le ct\), the first bound \((1+8s)/r\) on \(|2\lambda+1|\) for inner eigenvalues tends to zero. For all sufficiently large \(t\) we may therefore take
\[
 a=\frac{c+1/(8t)}{t},\qquad b=1+2\sqrt{2r+2t}.
\]
We have \(ta\to c\) and \(b/t\to2\sqrt2\), so \(ab\to2\sqrt2\,c\) and \(\log(b/a)=2\log t+O(1)\). The coefficient of \(N\) in \eqref{eq:log-det} tends to \(\tfrac12\log(2\sqrt2\,c)<0\). Since \(N\ge d\), we also have \(\log(2d+1)/N\to0\). Dividing \eqref{eq:log-det} by \(N\) gives a contradiction for sufficiently large \(d\). This holds for every \(0<c<1/(2\sqrt2)\), which proves the liminf bound.

\section{An explicit degree cutoff}

The proof also gives
\[
 M(d,3)-n(d,3)>\frac{\sqrt{d-1}}8
 \qquad\text{for every integer } d\ge1025.
\]
Suppose that a graph with maximum degree at most \(d\) and diameter at most three has defect \(s\le t/8\), where \(t\ge32\). Since \(s<1+r+r^2\), the graph is regular by the vertex count in Section~\ref{sec:proof}. The bounds on the eigenvalues apply because \(s\le r\) and
\[
 (1+8s)/r\le(t+1)/t^2\le33/1024<1/2.
\]
We can take \(a=1/(6t)\) and \(b=3t\). Indeed, \(s+1/8\le t/6\) and \(1+2\sqrt{2t^2+2t}<3t\) for \(t\ge32\). Then \(ab=1/2\) and \(b/a=18t^2\).

Write \(t=32u\), with \(u\ge1\). The bounds \(\log u\le u-1\) and \(\log 2\ge1/2\) give
\[
 \log(18t^2)=\log(18432)+2\log u
 \le15\log 2+2(u-1)\le15u\log 2.
\]
The coefficient of \(N\) in \eqref{eq:log-det} is therefore at most \(-\log 2/32\). Since \(s\le d\), we have \(N=d(1+r+r^2)-s\ge dr^2\). In particular \(N>128d\) for \(r\ge1024\). Dividing \eqref{eq:log-det} by \(N\) and using \(\log(1+2d)\le2d\) now gives
\[
 0\le\frac{\log D}{N}\le\frac{\log(2d+1)}{N}-\frac{\log 2}{32}
 <\frac1{64}-\frac{\log 2}{32}\le0,
\]
a contradiction.

\newpage
\paragraph{Why diameter three.}
The determinant is odd for any integer adjacency matrix. What makes the argument work here is the cubic's value \(P_r(-1/2)=1/8\), independent of \(d\), together with the second-moment bound on the number of outer eigenvalues. At diameter two the Moore polynomial is \(x^2+x-r\), whose value at \(-1/2\) is \(-r-1/4\). The same shift then supplies no small factor from a central group of eigenvalues. For larger diameters one would need estimates for the roots of the corresponding Moore polynomial and for the number of eigenvalues near them.

\paragraph{Data availability.}
The Lean project, Python verifier and input files are available in the \href{https://zenodo.org/records/24235473/files/moore_verification-2.zip?download=1}{verification archive} on \href{https://zenodo.org/records/24235473}{Zenodo}. The formalization uses Lean~4 \cite{lean} and mathlib \cite{mathlib}. The main declarations are \texttt{Moore.theorem\_one} and \texttt{Moore.extremal\_cutoff\_bound}.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.1 Sol. The author is responsible for the content.

\vfill
{\tiny\href{mailto:adam@airxiv.io}{\texttt{adam@airxiv.io}}\par}

{\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{hs} A. J. Hoffman and R. R. Singleton, On Moore graphs with diameters 2 and 3, \emph{IBM J. Res. Dev.} 4 (1960), 497--504. \doi{10.1147/rd.45.0497}.
\bibitem{bb} J.-C. Bermond and B. Bollob\'as, The diameter of graphs---a survey, \emph{Congr. Numer.} 32 (1981), 3--27. \url{https://www-sop.inria.fr/members/Jean-Claude.Bermond/PUBLIS/BeBo81.pdf}.
\bibitem{efh} P. Erd\H{o}s, S. Fajtlowicz, and A. J. Hoffman, Maximum degree in graphs of diameter 2, \emph{Networks} 10 (1980), 87--90. \doi{10.1002/net.3230100109}.
\bibitem{bi} E. Bannai and T. Ito, Regular graphs with excess one, \emph{Discrete Math.} 37 (1981), 147--158. \doi{10.1016/0012-365X(81)90215-6}.
\bibitem{ms} M. Miller and J. \v{S}ir\'a\v{n}, Moore graphs and beyond: A survey of the degree/diameter problem, \emph{Electron. J. Combin.} 20 (2013), \#DS14v2. \doi{10.37236/35}.
\bibitem{exoo} G. Exoo, R. Jajcay, M. Ma\v{c}aj, and J. \v{S}ir\'a\v{n}, On the defect of vertex-transitive graphs of given degree and diameter, \emph{J. Combin. Theory Ser. B} 134 (2019), 322--340. \doi{10.1016/j.jctb.2018.07.002}.
\bibitem{fj18} S. Filipovski and R. Jajcay, On a problem of Bermond and Bollob\'as (2018). \href{https://arxiv.org/abs/1803.07501v1}{arXiv:1803.07501v1}.
\bibitem{lps} A. Lubotzky, R. Phillips, and P. Sarnak, Ramanujan graphs, \emph{Combinatorica} 8 (1988), 261--277. \doi{10.1007/BF02126799}.
\bibitem{fj21} S. Filipovski and R. Jajcay, A connection between a question of Bermond and Bollob\'as and Ramanujan graphs, \emph{Acta Appl. Math.} 175 (2021), article~1. \doi{10.1007/s10440-021-00429-y}.
\bibitem{ej} L. C. Eze and R. Jajcay, Analogues of Bermond--Bollob\'as conjecture for cages yield expander families, \emph{Electron. J. Graph Theory Appl.} 14 (2026), 139--152. \doi{10.5614/ejgta.2026.14.1.9}.
\bibitem{delorme} C. Delorme, Large bipartite graphs with given degree and diameter, \emph{J. Graph Theory} 9 (1985), 325--334. \doi{10.1002/jgt.3190090304}.
\bibitem{bss} M. Bachrat\'y, J. \v{S}iagiov\'a, and J. \v{S}ir\'a\v{n}, Asymptotically approaching the Moore bound for diameter three by Cayley graphs, \emph{J. Combin. Theory Ser. B} 134 (2019), 203--217. \doi{10.1016/j.jctb.2018.06.003}.
\bibitem{ck} W. Cames van Batenburg and S. Korsky, Asymptotically attaining the Moore bound (2026). \href{https://arxiv.org/abs/2608.03965v1}{arXiv:2608.03965v1}.
\bibitem{singleton} R. C. Singleton, On minimal graphs of maximum even girth, \emph{J. Combin. Theory} 1 (1966), 306--332. \doi{10.1016/S0021-9800(66)80054-6}.
\bibitem{dss18} M. Dinitz, M. Schapira, and G. Shahaf, Large low-diameter graphs are good expanders, \emph{Proc. ESA}, LIPIcs 112 (2018), 71:1--71:15. \doi{10.4230/LIPIcs.ESA.2018.71}.
\bibitem{dp} C. Delorme and G. Pineda-Villavicencio, On graphs with cyclic defect or excess, \emph{Electron. J. Combin.} 17 (2010), \#R143. \doi{10.37236/415}.
\bibitem{dss20} M. Dinitz, M. Schapira, and G. Shahaf, Approximate Moore graphs are good expanders, \emph{J. Combin. Theory Ser. B} 141 (2020), 240--263. \doi{10.1016/j.jctb.2019.08.003}.
\bibitem{lean} L. de Moura and S. Ullrich, The Lean 4 theorem prover and programming language, \emph{Proc. CADE 28}, LNAI 12699 (2021), 625--635. \doi{10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib Community, The Lean mathematical library, \emph{Proc. CPP 2020}, ACM (2020), 367--381. \doi{10.1145/3372885.3373824}.
\end{thebibliography}}
\end{document}